\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=.96in,top=.84in,bottom=.87in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathrsfs,mathtools,microtype,xcolor}
\usepackage[unicode,colorlinks,allcolors=blue!40!black,bookmarksnumbered]{hyperref}
\definecolor{colp}{HTML}{17527A}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\sym}{\mathfrak S}
\newcommand{\Symn}{\sym_n}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\prj}{\mathrm{pr}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\defect}{\Delta}
\newcommand{\oddp}{\mathcal I}
\newcommand{\allp}{\mathcal J}

\hypersetup{pdftitle={Tensor summands of Lie powers and hook multiplicities},pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\title{\vspace{-6mm}\textcolor{colp}{Tensor summands of Lie powers\\and hook multiplicities}}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\begin{document}
\maketitle
\vspace{-10mm}
\begin{abstract}
We prove both conjectures of Bryant, Lim and Tan on the proportions
of tensor summands in Lie powers and of projectives in Lie modules.
In every positive characteristic, including in degrees that are powers
of the characteristic, the missing proportions are at most
$560n(100/101)^n$. A single natural tensor summand also works
simultaneously in each multidegree. With $r$ letters outside a most
frequent letter the relative loss is at most
$C\exp(-c r\log(en/r))$ for $r\ge2$. The largest possible loss in
this range is $3/(n-1)$ in sufficiently large composite prime-power
degree in the corresponding characteristic. In contrast, the weight
$(n-1,1)$ can be missed altogether. We give sharp sparse estimates
by comparing free generators with traces of cycles. For odd primes we also determine the entire hook part of the
ordinary character of the lifted projective summand. The recursion
uses two differentials on free Lie superalgebras. It gives exact
weight losses whenever $r$ is less than the characteristic.
\end{abstract}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

Let $k$ be a field of characteristic $p>0$. Write $T_n(V)=V^{\otimes n}$
and $L_n(V)\subset T_n(V)$ for the $n$th homogeneous part of the free
Lie algebra, using the ordinary commutator, also in characteristic two.
Let $\Lie(n)$ be its multilinear part on $n$ distinct letters, acted on
by $\Symn$ by relabelling. It has dimension $(n-1)!$.
A \emph{tensor summand in $L_n$} will mean the image of an idempotent
acting by place permutations on $T_n$ with image in $L_n$. Such an
image is a natural direct summand of both functors. It remains so for
modules of any group.

Bryant, Lim and Tan \cite[Theorems 1.1 and 1.2]{BLT} proved that
the proportions in the next theorem tend to one if the degree runs
through integers other than powers of $p$. They conjectured in each
case that the restriction could be dropped. The summands used there
come from the Bryant--Schocker decomposition \cite{BS} and are zero
in the outstanding degrees. The projective question is also motivated
by the functorial decompositions of tensor algebras of Selick and
Wu \cite{SW}.

\begin{thm}\label{th:main}
For each $p,n$ there is a tensor summand $P_n$ in $L_n$, defined
over $\F_p$, such that for every $k$ as above and $\dim V\ge2$,
\[
   1-\frac{\dim P_n(V)}{\dim L_n(V)}
       \le 560n(100/101)^n .
\]
Its multilinear part is a maximal projective summand of $\Lie(n)$,
and
\[
   1-\frac{\dim\Lie(n)^{\prj}}{(n-1)!}\le 560n(100/101)^n .
\]
Here $V$ is finite dimensional. In particular, the two limits hold
even with varying characteristic and dimension.
\end{thm}

One can read the proof of Theorem~\ref{th:main} in
Sections~\ref{sec:tensors}--\ref{sec:ordinary} independently.
We use Lie powers in \emph{different} degrees to reach a degree which
has no useful coprime divisor. For example, in characteristic two
the commutator of the degree-three and degree-five generators gives
a tensor summand in degree eight. In high degree one must add a very
large number of such products without counting any of them twice.
We select them by the least cyclic rotation of each primitive word
on the alphabet of degrees. A logarithm measures what is left.
The underlying generator constructions have precedents in the
coalgebra decompositions of Li, Lei and Wu \cite[Theorems 5.3, 6.1
and (6.1)]{LLW}. We give the required versions below, including a
finite multilinear argument for the larger choice of generators.

\subsection*{Every weight at once}
For a nonnegative content vector $\alpha$ of sum $n$ let $P_\alpha$
and $L_\alpha$ denote the subspaces of the given content. Put
\[
 M_\alpha=\binom n\alpha,\qquad
 r=n-\max_i\alpha_i,\qquad
 \defect_\alpha=1-\frac{\dim P_\alpha}{\dim L_\alpha}
 \quad(\dim L_\alpha>0).
\]
We take $P_n$ as in Theorem~\ref{th:main}, maximal on distinct
letters. Its weight dimensions are independent of the choice, and
dominate those of any tensor summand in $L_n$. The maximality here
concerns the natural functor. A given representation of a particular
group can have further splittings.

\begin{thm}\label{th:content}
There are absolute constants $c,C>0$ such that for $r\ge2$,
\[
   \defect_\alpha\le C\exp\{-c r\log(en/r)\}.
\]
Uniformly in $p$ and $\alpha$ one has
$\sup_{r\ge3}\defect_\alpha=o(1/n)$ as $n\to\infty$.
For $n\ge4$, the loss in \emph{dimension}, $\dim L_\alpha-\dim P_\alpha$,
for the remaining nonconstant weights is as follows.
\[
\begin{array}{c|ccc}
 & (n-1,1)&(n-2,2)&(n-2,1,1)\\ \hline
 n=p                         &1&1&2\\
 n=p^a,\ a\ge2              &1&1&3\\
 n\text{ not a power of }p   &0&0&\mathbf 1_{\{p=2,\ 2\mid n\}}
\end{array}
\]
In particular, for all sufficiently large $n$, the largest relative
loss over all $p$ and all contents with $r\ge2$ is at most $3/(n-1)$.
Equality holds precisely in composite prime-power degree, in its
defining characteristic and at content $(n-2,1,1)$ up to permutation.
\end{thm}

\begin{thm}\label{th:sparse}
For fixed $p$ and $r\ge p+1$ one has
\[
  \defect_\alpha\le C_p^r (r/n)^{(1-1/p)r}.
\]
If $p\mid n$, $p\mid r$ and $2p\le r\le pn/(p+1)$, then at
$\alpha=(n-r,r/p,\ldots,r/p)$ with $p$ equal tail multiplicities,
\[
  \defect_\alpha\ge (ep)^{-r}(r/n)^{(1-1/p)r}.
\]
Thus the power of $n$ for these fixed tails is exact, and the
leading term of $\log\defect_\alpha$ is also determined if $r$
grows with $r=o(n)$ along the indicated degrees.
\end{thm}

The proof for weights uses two different ways to choose generators.
A parsing of multiset permutations proves exponential decay in $r$.
Near the weight $(n)$ we also use generators in degrees divisible
by $p$. Sparsity of the omitted powers of $p$ leads to a Catalan
bound. The constant in Theorem~\ref{th:content} requires a separate
calculation on pairs. In gap coordinates its last unknown rank is
controlled by the additive two-cocycle of degree $p^a$ from formal
group theory.

\subsection*{Hook multiplicities}
The projective part is considerably more difficult to identify than
a summand witnessing a lower bound. For instance the usual formula
for the ordinary Lie character does not split it into its projective
and remaining parts in the principal block. For nonprincipal blocks
see Erdmann and Tan \cite{ETB} and Bryant and Erdmann \cite{BE}.

For every odd $p$, Theorem~\ref{th:hooks} computes \emph{all} hook
multiplicities in the characteristic-zero lift of the projective
part, including in arbitrary prime-power degrees. The input consists
only of the ordinary Lie hook multiplicities in degrees $n,n/p,\ldots$.
The recursion adds intervals of two lengths. It comes from keeping
track of two differentials in the free Lie superalgebra on one even
and one odd letter. Each differential separately is governed by the
calculation of Cohen, Moore and Neisendorfer \cite{CMN}. The joint
calculation singles out exactly the projective ranks.

Here is a consequence going beyond the table. For $0<r<p$ let
$s$ be the number of colors among the $r$ other letters.
The dimension loss is $s$ for $n=p$, $2^s-1$ for $n=p^a$ with
$a\ge2$, and zero otherwise (Corollary~\ref{cor:tail}).
Thus in this range even the multiplicities of the individual
tail colors cease to matter. Corollary~\ref{cor:hookrate} gives
a sharp asymptotic for the proportion counted by hooks.

\section{Natural summands and words of degrees}\label{sec:tensors}

We recall the elementary passage between labelled words and functors.
Write $T[I]$ for the vector space of all linear orders on a finite set
$I$, with an order identified with the word listing its letters. Thus
$T[n]$ is free of rank one over $k\Symn$. An equivariant map between
finite sums of $T[n]$ is a matrix of place permutations with coefficients
in $k$. The same matrices act on tensor powers, preserving compositions
and content. This also holds for their idempotent summands. In particular,
an injection on distinct letters, from such a summand into another,
splits there by self-injectivity of $k\Symn$. Extending the inverse on
its image by projection, and using the same matrices, gives a splitting
on every $V$. The image of a spanning family of multilinear expressions
is obtained by all substitutions of vectors for its letters. We use
this observation only for spans and for split maps, so no polarization
in a finite field is needed.

Here is a choice of summand that works simultaneously in all fields
and weights. Over $\F_p$ put $R=\F_p\Symn$ and $I=\Lie(n)\subset R$,
a left ideal under the identification above. Choose an idempotent
$e\in I$ with $Re$ maximal by inclusion. Every projective submodule
of $I$ is of this form for some idempotent, since its inclusion
into $R$ splits. Conversely, right multiplication by $e$ exhibits
$Re$ as a summand both in $I$ and in $R$.

In fact $I(1-e)$ lies in the Jacobson radical of $R$. Otherwise
this left ideal contains a nonnilpotent element by the radical
criterion. Some positive power is a nonzero idempotent $f$, since
$R$ is finite. Then $fe=0$ and $g=e+f-ef$ satisfies $eg=e$,
$fg=f$, hence $g^2=g$. This contradicts maximality since
$f\notin Re$. The radical is nilpotent, so its scalar extension
is a nilpotent ideal. Thus after any extension, with $I,R,e$
now denoting the extended objects, $I=Re\oplus I(1-e)$ still has
projective-free complement.

More explicitly, for any idempotent $f\in I$ the element
$x=f-fe$ is nilpotent. Since $f(1-x)=fe$, putting $b=(1-x)^{-1}$
gives $feb=f$. On every tensor power right multiplication by $e$
therefore embeds the image of $f$ in the image of $e$, with inverse
on that subspace given by $b$. All operators preserve content.
We take $P_n$ to be the image of $e$. In particular it dominates
every tensor summand in $L_n$ in every weight. Here we use that
the multilinear image of any such projection is contained in $I$,
and that substitutions in $I$ are Lie elements.

Let $H$ be a graded Lie subalgebra of $L(V)$ and $A_i$ a homogeneous
lift of its indecomposables $(H/[H,H])_i$. We use the standard fact
that $H$ is free on $A=\bigoplus_i A_i$. Indeed $H$ is free by
Shirshov--Witt, and the lifts generate by induction on degree. A
relation in the lifts would give a relation in their independent
linear parts by taking the lowest word length with respect to any
free basis. By Poincar\'e--Birkhoff--Witt (PBW), $T(A)$ embeds in
$T(V)$. We use these usual free Lie results, Lazard elimination and
Lyndon bracketing as in \cite{R}.

\begin{lem}\label{lem:small}
Take $H$ generated by all $L_i(V)$ with
$i\in\oddp=\{i\ge2:p\nmid i\}$. The $A_i$ can be chosen as natural
tensor summands. They vanish outside $\oddp$.
\end{lem}
\begin{proof}
Proceed by increasing degree. In a new degree $i\in\oddp$, the part
already generated is the degree-$i$ part of $L(\bigoplus_{j<i}A_j)$.
It is a summand of the corresponding tensor algebra component.
For clarity, on this algebra give generators their original degrees,
let $D$ multiply by degree and let $S$ be the antipode, making each
generator primitive. The convolution $S*D$ takes a word
$b_1\cdots b_k$ to $\deg(b_1)[b_1,\ldots,b_k]$, with brackets nested
on the left. This follows by appending one primitive letter and using
the antipode identity on the nonempty prefix. On primitives it equals
$D$. Division by $i$ therefore gives the desired projection. This
also gives the usual projection on $L_i(V)$.

Each tensor product of earlier generators is a summand of $T_i$,
and the direct sum over the ordered lists of degrees is a summand of
a finite sum of copies of $T_i$. All maps just used are given by
place permutations. The inclusion of the part already generated
in $T_i$ thus splits naturally by the labelled-word observation.
Take the complement inside $L_i$. The quotient being split is precisely
the new generator space: all brackets of total degree $i$ involve only
smaller degrees. Freeness on any such lifts justifies the next step.
\end{proof}

Order the degree alphabet by increasing degree, using only positive
degrees. A word is primitive if it is not a proper concatenation
power. Each primitive cyclic class has a unique Lyndon word $w$, its
least rotation. Write $|w|$ for the sum of its letters, and put
$A_w=A_{w_1}\otimes\cdots\otimes A_{w_s}$ for a word of length $s$.

\begin{lem}\label{lem:words}
Whenever the $A_i$ have been chosen as natural tensor summands, there
are natural direct sums of vector spaces
\[
  L(A)_n=\bigoplus_{\substack{w\ {\rm Lyndon},\ k\ge1\\ k|w|=n}}
                L_k(A_w).
\]
The sum of all terms with $p\nmid k$ is a tensor summand in $L_n$.
In particular the terms with $k=1$ alone give one.
\end{lem}
\begin{proof}
Bracket $A_w$ by the standard bracketing of $w$, keeping the tensor
slots separate even for equal degrees. In the decomposition of $T(A)$
by degree words the first term is the original tensor in degree word
$w$, with coefficient one. This follows inductively from the Lyndon
factorization $w=uv$ and $uv<vu$. For a product of $k$ such tensors
the first degree word is $w^k$ and its coefficient map is still the
identity on the concatenated slots. Restrict to $L_k(A_w)$.
Distinct pairs $(w,k)$ give distinct first words, so the sum is direct.

For equality, use PBW and the formal identity
\begin{equation}\label{eq:necklace}
       -\log(1-\textstyle\sum_i a_i)
       =\sum_{w\ {\rm Lyndon}}\sum_{k\ge1}\frac{a_w^k}{k},
       \qquad a_w=\prod_j a_{w_j}.
\end{equation}
Indeed a $k$th power of a primitive word of length $s$ contributes
$s$ distinct rotations, each weighted by $1/(ks)$. With $a_i$ the
graded dimension of $A_i$, exponentiation identifies the Hilbert
series of $T(A)$ with the product of those of $T(A_w)$. PBW, or
comparison in each successive degree, gives equality of Lie dimensions.
The same argument works with multigraded dimensions. All numerical
series here are over the rationals.
For $p\nmid k$, ordinary Dynkin projection on $k$ slots shows that
the source of the displayed injection for these terms is a summand
of a finite sum of tensor powers. The injection splits on all $V$
as above.

For the $k=1$ terms one can write this splitting explicitly.
On labelled words let $d_w$ project the consecutive blocks to
their generator spaces and let $b_w$ apply this projection followed
by bracketing. We write both as right multipliers, so $d_w b_w=b_w$.
The leading terms show that $\sum_w r_w b_w=0$ implies
$r_w d_w=0$ for every $w$. Consequently $\sum_w r_w b_w\mapsto r_v d_v$
is well defined and $R$-linear on the image.
Extend to $R$ by self-injectivity, obtaining right multiplication
by $s_v$ with $b_w s_v=\delta_{wv}d_w$. Now
$\sum_v s_v b_v$ is an idempotent in $I$ fixing all $b_w$ on the
right. On every alphabet the $s_v$ recover the separate components,
giving the same direct sum after substitution.
\end{proof}

\section{The exact counting identity}\label{sec:counts}

Use commuting variables $x_1,\ldots,x_d$ for a basis of $V$ and put
$X_0=\sum x_i$. For a graded subspace $W$ write $\ch W$ for its
multigraded dimension series. Let $U_i$ be homogeneous free generators
of the derived algebra $L'=\bigoplus_{i\ge2} L_i$. They can be chosen
homogeneous in content. Their series is
\begin{equation}\label{eq:B}
 B=\sum_{i\ge2}\ch U_i=1-\frac{1-X_0}{\prod_j(1-x_j)} .
\end{equation}
In fact $T(V)$ has the PBW series of the product of $T(U)$ with the
symmetric algebra on $V$. In positive content $\alpha$ the coefficient
in $B$ is the size of the support of $\alpha$ minus one.

Write $B=B_0+B_1$ according as $p$ divides the total degree or does
not. For the smaller choice of generators in Lemma~\ref{lem:small},
\begin{equation}\label{eq:A}
                    A=\sum_i a_i=\frac{B_1}{1-B_0},
                    \qquad a_i=\ch A_i .
\end{equation}
To see this, let $U^0,U^1$ be the corresponding parts of $U$.
The ideal of $L'$ generated by $U^1$ is free on
$[U^1,U^0,\ldots,U^0]$, including zero copies of $U^0$, by Lazard
elimination. These generators all have degree prime to $p$. Conversely,
the quotient is generated in degrees divisible by $p$. This identifies
the ideal with $H$ and proves \eqref{eq:A} by abelianization. No
equivariance of the auxiliary spaces $U_i$ is required.

Let $Q$ count only the $k=1$ terms of Lemma~\ref{lem:words} for this
choice of $A$. Then
\begin{equation}\label{eq:loss}
 -\log(1-X_0)-Q =
 \sum_i-\log(1-x_i)-\log(1-B_0)
       +\sum_{w\ {\rm Lyndon}}\sum_{k\ge2}\frac{a_w^k}{k}.
\end{equation}
Indeed $(1-B_0)(1-A)=1-B$, so this follows by
\eqref{eq:necklace}. All three terms on the right have nonnegative
coefficients. The coefficient at $\alpha$ on the left is
$M_\alpha/n-[\boldsymbol x^\alpha]Q$. By the multigraded Witt formula,
or counting primitive necklaces of letters, $\dim L_\alpha\le M_\alpha/n$.
Consequently
\begin{equation}\label{eq:compare}
 \defect_\alpha\le
    1-\frac{n[\boldsymbol x^\alpha]Q}{M_\alpha}.
\end{equation}
The same comparison holds with all contents summed, using $d^n$ for
$M_\alpha$.

We record also the elementary comparison in the other direction.
For nonconstant content the number of nonprimitive linear words is
at most $M_\alpha/2$. Indeed if $k\ge2$ divides all multiplicities,
the number of $k$th powers is $M_{\alpha/k}$. Independent permutations
in $k$ successive blocks give $M_{\alpha/k}^k\le M_\alpha$. Thus if
$M_{\alpha/k}\ge3$, the ratio $M_{\alpha/k}/M_\alpha$ is at most
$3^{1-k}$. Otherwise the nonzero counts are $k,k$, and the same
bound follows from $\binom{2k}k\ge 2\cdot3^{k-1}$ by induction.
Summing over $k\ge2$ gives
\begin{equation}\label{eq:baseline}
                    \dim L_\alpha\ge M_\alpha/(2n).
\end{equation}

\section{A radius independent of dimension and characteristic}\label{sec:ordinary}

Set $x_j=z/d$ for every $j$, and use the same symbols for the resulting
series. All evaluations at $R=101/100$ in this section are of the
nonnegative terms on the right of \eqref{eq:loss}. We do not evaluate
$-\log(1-z)$ there.

First,
\[
 B(R)=1+\frac{R-1}{(1-R/d)^d}\le\frac{25}{24}.
\]
Indeed Bernoulli's inequality applied with exponent $d/2$ gives
$(1-R/d)^{d/2}\ge1-R/2$. In $B_1$ retain degree $s=2$ if $p$ is odd,
and $s=3$ if $p=2$. Its contribution $b$ at $R$ is respectively
\[
           R^2\frac{d-1}{2d},\qquad R^3\frac{d^2-1}{3d^2}.
\]
Both lie in $[1/4,3/5]$. Thus $B_0(R)\le19/24$, and
\[
  A(R)=1+\frac{B(R)-1}{1-B_0(R)}\le 6/5.
\]
Write $t_i=a_i(R)$. Since $t_s=b$ and the other $t_i$ sum to at most
$6/5-b$, we have
\[
  \max t_i\le19/20,\qquad
  \sum t_i^2\le b^2+(6/5-b)^2\le193/200 .
\]

For repetition number $k+2$, put $u_k=\sum t_i^{k+2}$. Summing
over all nonempty ordered words instead of Lyndon words, and dropping
the logarithmic denominators, gives
\[
    \sum_{k\ge0}\frac{u_k}{1-u_k}
        \le\frac{193}{7}\sum_{k\ge0}(19/20)^k=\frac{3860}{7}.
\]
The two other terms on the right of \eqref{eq:loss} contribute at most
$R/(1-R/d)<3$ and $B_0(R)/(1-B_0(R))<4$. Their combined total with
the repeats is less than $560$. By nonnegativity this proves
\[
              0\le \frac1n-[z^n]Q\le560 R^{-n}.
\]
The comparison following \eqref{eq:compare} proves the first part of
Theorem~\ref{th:main}. In fact the estimate uses the larger denominator
$d^n/n$ in place of $\dim L_n(V)$ in the fraction being subtracted
from one.

Write $Q_n(d)=d^n[z^n]Q$, undoing the normalization.
For fixed $n,p$ the contribution to
$\dim P_n(k^d)$ from tensors on distinct letters is
$\binom dn\dim\Lie(n)^{\prj}$. The remaining tensors span a space of
dimension at most $\binom n2 d^{n-1}$ by the union bound over equal
slots. Hence, writing $u=\dim\Lie(n)^{\prj}$, we have
\[
  1-560nR^{-n}\le \frac{nQ_n(d)}{d^n}
   \le \frac{n\dim P_n(k^d)}{d^n}
   \le \frac{u}{(n-1)!}+\frac{n\binom n2}{d}.
\]
Here $n!\binom dn\le d^n$, also for $d<n$. Letting $d\to\infty$
proves the second assertion of Theorem~\ref{th:main}. The uniform
bound can exceed one in small degrees. We make no claim of optimality
for its constants.

\begin{rem}
Exponential decay cannot be improved to superexponential decay uniformly
for Lie powers. For $n=p^a$, take $V$ to be the regular module of
a cyclic group of order $p$. A generator has trace $-p^{n/p}/n$
on the ordinary Lie power, by Witt's formula. Every summand of $T_n(V)$
is free over the modular cyclic group algebra. A free submodule of
the modular Lie power lifts to a free submodule of the same rank in
the Lie lattice by lifting the orbit generators: independence modulo
$p$ implies independence in characteristic zero. The trace is therefore
bounded in absolute value by the omitted dimension. This also bounds
the best possible approximation for this particular group and module.
\end{rem}

\section{A bound away from the first row}\label{sec:large}

\begin{prop}\label{prop:large}
For each $\eta\in(0,1)$ there are $C_\eta,c_\eta>0$ such that
$\defect_\alpha\le C_\eta e^{-c_\eta n}$ when $r\ge\eta n$.
The constants are independent of the number of colors and of $p$.
\end{prop}
\begin{proof}
Order the colors. Call a word a block if its first letter is strictly
larger than the second and its suffix from the second letter on is
weakly increasing. Its enumerator is $B$ in \eqref{eq:B}: choose
any first letter except the least one present. A concatenation of
blocks has a unique parsing, since the last block starts at the
rightmost descent. Remove that suffix and repeat. An arbitrary word
can leave an initial weakly increasing prefix.

Interpret $A$ in \eqref{eq:A} as a block of length prime to $p$ followed
by zero or more blocks of length divisible by $p$. This grouping, when
possible, is also unique. For nonconstant content the last two terms
of \eqref{eq:loss} are thus bounded coefficientwise by counts of the
following two disjoint types of linear words:
\begin{enumerate}
\item all blocks have length divisible by $p$ and there is no prefix,
\item the word is a concatenation of $A$-groups and the list of their
      total lengths is a proper power.
\end{enumerate}
In the second case \eqref{eq:necklace} gives weight one over the length
of the list to each linear realization of that list, at most one.
The groups themselves need not repeat.

Partition the alphabet into low and high colors, with at least $\eta n/2$
letters on either side. This is possible by stopping when the first
side reaches $\eta n/2$, since a single color adds at most $(1-\eta)n$.
Put the low colors first. Choose distinct $u,v\ge2$ prime to $p$
with $u+v\le8$: use $(3,5)$ for $p=2$, $(2,4)$ for $p=3$, and
$(2,3)$ otherwise. In a window of eleven slots mark the following
event. There are three high letters, in slots
\[
                     1,\quad 1+u,\quad 1+u+v
\]
or with $u,v$ exchanged. The subsequence of the eight low letters is
weakly increasing. Call such a window good. There is a fixed-point-free
switch on it interchanging the two arrangements, retaining the orders
within both kinds of letters.

Every high letter in a good window starts a block in the parsing
from the right: it starts a descent and the next position does not.
There are no other descents between these three. The first two block
lengths are precisely $u,v$ in one order. In particular, the first
type of word is impossible. The switch does not change any other
block boundaries or the presence of a prefix. If the second type
is possible, the two affected group lengths occupy consecutive places,
and change from $(u,v+b)$ to $(v,u+b)$, where $b$ is fixed by the
following blocks. The affected pairs for disjoint good windows never
overlap. In particular, the number of groups remains fixed.

Use $J=\lfloor\eta n/44\rfloor$ disjoint windows at the start of a
uniformly chosen multiset permutation. At every step, conditional on
the preceding windows, the probability of a good window is at least
some $\gamma_\eta>0$ for all sufficiently large $n$. There are at
least $\eta n/4$ letters of either kind left, and conditional on the
positions and multisets, the low subsequence has probability at least
$1/8!$ of being in order. For the number $Z$ of good windows, successive
conditioning gives
\[
   \mathbb E\,2^{-Z/2}\le
   \big(1-\gamma_\eta(1-2^{-1/2})\big)^J,\qquad
   \Pr(Z=0)\le(1-\gamma_\eta)^J .
\]

On an orbit of the switches all $2^Z$ settings are equally likely.
If the group list is a proper power with root length $h$, then its
first and last $h$ entries are disjoint and each determines the entire
list. The numbers of switches meeting those two segments sum to at
most $Z+1$, since only one adjacent pair could meet both. Thus at most
$2^{(Z+1)/2}$ settings work for this $h$: the shorter description by
one end determines the list, which determines every switch. There are
at most $n$ choices of $h$. The two types together have probability
at most $\Pr(Z=0)+\sqrt2 n\,\mathbb E\,2^{-Z/2}$.
Multiplication by $n$ in \eqref{eq:compare} preserves exponential
decay.
\end{proof}

\section{Filling all degrees other than powers of the characteristic}\label{sec:gen}

The following version of the generator construction is used only
for the weight estimates near $(n)$. It is the part of
\cite[Theorem 5.3 and (6.1)--(6.5)]{LLW} concerning ordinary
Lie elements and linear summands. For the set of all non-powers of
$p$, see in particular \cite[Corollary 6.3]{LLW}. If
$1\in\mathcal S$, the degree-one generators alone suffice.
We give an argument on labelled
words. This also explains why generators in a degree divisible by $p$
can be chosen compatibly with all smaller ones.

\begin{prop}\label{prop:largegen}
Let $\mathcal S$ be a set of positive integers closed under division
by $p$ whenever that division is possible. The Lie subalgebra $H$
generated by the $L_i$, $i\in\mathcal S$, is free on natural tensor
summands $D_i\subset L_i$, zero for $i\notin\mathcal S$.
\end{prop}

For disjoint sets take concatenation as product. For a split
$I=J\sqcup K$, the coproduct $\delta_{J,K}$ sends a word to the
tensor of its subwords on $J,K$ in the induced orders. A family of
linear maps preserving all these coproducts and the empty word will
be called a coalgebra map. A primitive has zero coproduct at all
splits into two nonempty sets. On distinct letters the primitives
are the multilinear Lie words. Here and below this follows from PBW:
choose bases of Lie words on all nonempty subsets, and order the
factors by their least labels. A multilinear PBW basis vector consists
of a partition decorated by one basis element on each block. A
coproduct separates the factors when the split respects every block,
and is zero otherwise. For a given split the nonzero outputs are
distinct basis elements.

\begin{lem}\label{lem:retract}
Suppose that $B=T(D)$ embeds in $T$ on labelled words by multiplication
of primitive generators, and each $D_i$ is a tensor summand.
Through any given finite degree there exists a natural coalgebra
retraction $r:T\to B$ on labelled words.
\end{lem}
\begin{proof}
The decorated PBW description holds equally for $B$, using bases
of $L(D)$ on subsets. In particular any family of elements
$z_{J,K}\in B[J]\otimes B[K]$ on proper splits, compatible with
interchange and with both ways of taking a threefold coproduct, is
the family of coproducts of an element of $B[I]$. Indeed a decorated
partition with at least two blocks has a coefficient at every
split respecting its blocks. These coefficients agree. One may
split off a single block from one side by passing through a threefold
split. Two cuts isolating single blocks are compared by isolating
both, or by interchange if there are only two blocks. Use the
common coefficient for this partition and zero for the single-block
part.

Given the retraction on proper subsets, apply these smaller maps to
each proper coproduct in $T[I]$. The values have exactly the stated
compatibilities. This gives an equivariant map to the image of the
joint proper coproduct on $B[I]$, equal there to the joint coproduct
on inputs from $B[I]$. Now $B[I]$ is projective, by tensoring the
earlier generators over the ordered lists of degrees. Choose an
equivariant complement in $T[I]$. It too is projective and its map
to that image lifts to $B[I]$. Extend by the identity on $B[I]$ and
transport by bijections. Induction starting with the empty word
proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:largegen}]
At a new degree $n=mp^a\in\mathcal S$, $p\nmid m$, take $D$ to consist
of the generators already chosen in smaller degrees. Use
Lemma~\ref{lem:retract} afresh through $n$, regarding $r$ as an
endomorphism by inclusion. Its restriction to the primitives is
the identity in degrees $mp^b<n$, since all of these are in
$\mathcal S$.

We construct a filter through degree $n$. The convolution of two
coalgebra endomorphisms is the sum over ordered splits, including
empty sides, of applying the maps to the two subwords and multiplying.
It is a coalgebra map by cocommutativity, and is the sum of the two
maps on primitives. The antipode $S$, signed reversal, is also a
coalgebra map. Work temporarily over a splitting field for all
prime-to-$p$ roots of unity of orders at most $n$. For each $h$
prime to $p$ with $mh\le n$, convolve the degree scalings
$w\mapsto\zeta^{|I|}w$ over all $(mh)$th roots $\zeta$. Use this
family with multiplicity the integer in $[0,p-1]$ representing
$\mu(h)/(mh)$ in $\F_p$. Convolving all families in any fixed order
gives a map $f$. On primitives of positive degree $j\le n$ its scalar
is
\[
       \sum_{\substack{mh\mid j\\p\nmid h}}\mu(h)
         =\mathbf1_{\{j=mp^b,\ b\ge0\}}.
\]
Set $F=f*(S\circ r\circ f)$. On primitives it is zero in positive
degrees $<n$ and $1-r$ in degree $n$.

The $j$th \emph{composition} power of $F$ kills positive degrees at
most $j$ for $j<n$. Indeed, after the preceding iterations every
proper coproduct in degree $j$ vanishes. Thus $F^{\circ n}$ in
degree $n$ is an equivariant projection onto the kernel of
$r:\Lie(n)\to L(D)[n]$. This kernel is defined over the ground field.
Applying a ground-field linear functional taking $1$ to $1$ to the
matrix entries gives a projection with the same property over that
field. Let $D_n$ be its image, extended by place permutations.

On labelled Lie words the decomposition into the old part and this
new kernel is direct. It remains direct after substitution: $r$ is a
matrix of place permutations fixing the old part and killing the new
one. The two spaces span after substitution, since brackets and the
tensors substituted for the labelled generators span. The old part
in degree $n$ is the bracket subspace of $H$ in this degree. We have
therefore chosen another lift of the indecomposables, so freeness
and PBW give the tensor embedding for the next step.
\end{proof}

From now on use
$\allp=\{i\ge1:i\ne p^a\text{ for }a\ge0\}$ for $\mathcal S$ and
write $D$ for the resulting generator series as well as its space.
The roles of $A$ and $D$ differ. The simple formula \eqref{eq:A}
works for $A$, whereas $L(D)$ fills \emph{every} degree outside the
powers of $p$.

\section{Near the first row}\label{sec:sparse}

Call a most frequent letter $x$ and put $Y=\sum_j y_j$ for the sum
of the other variables. We call the total degree in $\boldsymbol y$
the tail degree. Keep all the $y_j$ separate and compare polynomials
coefficientwise, denoting this order by $\preceq$.
Let $E$ be a multigraded vector space complement of $L(D)$ in $L$,
with the one line $kx$ also removed. Its nonzero total degrees are
powers of $p$ including $1$, and it has strictly positive tail degree.
Write $G=\ch\operatorname{Sym}(E)$. The PBW identity for the full
tensor algebra gives
\begin{equation}\label{eq:G}
        1-D=\frac{1-x-Y}{1-x}\,G,
        \qquad D+G=1+\frac{Y}{1-x}G .
\end{equation}
We write $G_{i,s}$ for the term of total degree $i$ and tail degree
$s$, leaving out the factor $x^{i-s}$, and use the same convention
for $D$ and $E$. Thus for $s\ge1$,
\begin{equation}\label{eq:recur}
          D_{i,s}+G_{i,s}=Y\sum_{j<i}G_{j,s-1}.
\end{equation}
In particular $D_{i,1}=Y$ for $i\in\allp$: no product of two
generators of $G$ has tail degree one.

\begin{lem}\label{lem:cat}
Let $q\ge1$, $\rho=e^{-1/q}$, and $H=C_0\log(eq)$ with an
absolute constant $C_0$. For all $s\ge1$,
\[
 \sum_{i\ge0}\rho^iG_{i,s}\preceq H^sY^s,\qquad
 \rho^i(D_{i,s}+E_{i,s})\preceq H^{s-1}Y^s .
\]
\end{lem}
\begin{proof}
For every integer $j\ge0$,
\[
      \sum_{p^a>j}\rho^{p^a-j}\le C_1\log(eq)=:B_* .
\]
Indeed, if $a$ is the first exponent with $p^a>j$, then
$p^{a+i}-j\ge2^i$. Put $d=\lceil\log_2 q\rceil$.
The first $d$ terms cost at most $d$. For $i=d+b$ the term
is at most $e^{-2^b}\le2^{-b-1}$, so $d+1$ suffices.
With
$S_s=\sum_i\rho^iG_{i,s}$ and $V_s=\sum_i\rho^iE_{i,s}$, this bound
and \eqref{eq:recur} imply $V_s\preceq B_* Y S_{s-1}$ by exchanging
sums. Removing a factor of a symmetric monomial gives
\[
   S_0=1,\qquad S_s\preceq\sum_{b=1}^s V_b S_{s-b}
      \preceq B_*Y\sum_{b=1}^s S_{b-1}S_{s-b}.
\]
One can first truncate in total degree throughout. The Catalan
recursion now gives $S_s\preceq 4^s B_*^sY^s$. Apply
\eqref{eq:recur} once more, using $E_{i,s}\preceq G_{i,s}$ and
$\rho^{i-j}\le1$ for $j<i$.
\end{proof}

\begin{prop}\label{prop:near}
Let $q=n/r$ and $r\ge2$. For an absolute constant $C$ one has
\begin{equation}\label{eq:upper}
 \defect_\alpha\le C^r q^{1-r}
 \left(\mathbf1_{\{n\notin\allp\}}H^{r-1}
       +\sum_{\substack{k,l\ge1,\ p\mid k,\ k\mid n\\ kl\le r}}
                q^{l-1}H^{r-kl}\right),
 \qquad H=C_0\log(eq).
\end{equation}
\end{prop}
\begin{proof}
Use the decomposition of Lemma~\ref{lem:words} for $D$. Outside
$L(D)$ we need only bound $E_{n,r}$, giving the first term by
Lemma~\ref{lem:cat} and $\rho^{-n}=e^r$. Inside it, omit only the
$L_k(D_w)$ with $p\mid k$. For a root of length $l$, the $kl$
factors in $D_w^{\otimes k}$ all have positive tail degree. There
are at most $\binom{r-1}{kl-1}\le2^r$ ways to assign these degrees.
For each assignment and each root word the lemma bounds the
contribution at total degree $n$ by $e^r H^{r-kl}Y^r$. The number
of root words is at most $\binom{n/k-1}{l-1}$. This is bounded by
$C_2^r q^{l-1}$, as is immediate for $l=1$ and follows for $l>1$
from
\[
       \binom{n/k-1}{l-1}\le
          q^{l-1}\left(\frac{er}{k(l-1)}\right)^{l-1}
          \le q^{l-1} e^r .
\]
Finally $M_\alpha=\binom nr[\boldsymbol y^{\alpha'}]Y^r$ for the tail
content $\alpha'$, and $\binom nr\ge q^r$. Divide by
\eqref{eq:baseline} and absorb $2r$ into the absolute exponential
factor.
\end{proof}

Here are three consequences, with constants allowed to increase.
For $r\ge3$ we have $H^{r-1}\le C^r q^{r/2-1}$ by
$\log(eq)=O(q^{1/4})$. Also $q^{l-1}H^{r-kl}\le C^r q^{r/2-1}$
since $k\ge2$ and $\log(eq)=O(\sqrt q)$. Thus
\begin{equation}\label{eq:root}
                       \defect_\alpha\le C^r q^{-r/2}
                       \qquad(r\ge3).
\end{equation}
For $q$ larger than a sufficiently large absolute constant this
implies $C'\exp(-c r\log(eq))$. For bounded $q$ use
Proposition~\ref{prop:large}. The case $r=2$ follows from
\eqref{eq:upper}, or the exact computation below. For uniform
$o(1/n)$ at $r\ge3$, take $r$ larger than a sufficiently large
multiple of $\log n$ in the exponential bound, and use
$(C\sqrt{r/n})^r$ for the remaining range.

For fixed $p$, $r\ge p+1$, use
$H\le C_p q^{1/p^2}$ for the first term of \eqref{eq:upper}, since
$(r-1)/p^2\le r/p-1$. For the sum use $H\le C_p q^{1/p}$ and $k\ge p$.
This proves the upper bound of Theorem~\ref{th:sparse}.

\section{A matching obstruction from a cycle}\label{sec:trace}

Take the content in the second assertion of Theorem~\ref{th:sparse}
and let $g$ cyclically permute the $p$ tail letters. All the word
orbits in this content have length $p$. Since the natural projection
commutes with $g$ and preserves content, $P_\alpha$ is free over
$k\langle g\rangle$. Work first over $\F_p$. Lift a set of free
generators to the integral Lie lattice in this content. This lattice
commutes with passage to fields, for instance by the Lyndon basis.
The translates of the lifted generators are independent over $\Q$.
Their span is a sum of regular representations, so
\begin{equation}\label{eq:trace}
              \dim L_\alpha-\dim P_\alpha
                \ \ge\ |\tr(g\mid L_{\alpha,\Q})|.
\end{equation}
The dimensions in this inequality are unchanged by field extension.

To compute the trace, let $D_0$ be diagonal with entries $x,y_1,\ldots,y_p$.
The desired number is the coefficient of $x^{n-r}\prod_j y_j^{r/p}$
in the ordinary Witt character
\[
   \tr(gD_0\mid L_n)=\frac1n\sum_{d\mid n}
            \mu(d)\tr((gD_0)^d)^{n/d}.
\]
For $p\nmid d$ the inner trace is $x^d$. For $p\mid d$ it is
$x^d+p(\prod y_j)^{d/p}$. The trace in \eqref{eq:trace}
is therefore
\begin{equation}\label{eq:propertrace}
 -\frac1n\sum_{\substack{b\mid n/p,\ b\mid r/p\\p\nmid b}}
       \mu(b)\binom{n/(pb)}{r/(pb)}p^{r/(pb)} .
\end{equation}
For such a $b$ put $A_b=\binom{n/(pb)}{r/(pb)}p^{r/(pb)}$.
Concatenation gives $A_b^b\le A_1$: mark $r/(pb)$ out of $n/(pb)$
slots in each block and color the marked slots in $p$ ways.
Also $A_b\ge4$, since $0<r/(pb)<n/(pb)$. Thus the terms with
$b>1$ have total absolute size at most
$A_1\sum_{b\ge2}4^{1-b}/n=A_1/(3n)$.
Using $\dim L_\alpha\le M_\alpha/n$ now gives
\[
       \defect_\alpha \ge
       \frac{2p^{r/p}\binom{n/p}{r/p}}{3M_\alpha}
       \ge (ep)^{-r}(r/n)^{(1-1/p)r}.
\]
Indeed $\binom{n/p}{r/p}\ge(n/r)^{r/p}$ and
$M_\alpha\le\binom nr p^r\le(en/r)^r p^r$.
This proves Theorem~\ref{th:sparse}.

\section{One or two letters off the first row}\label{sec:pairs}

The one-letter case is closely related to the criterion of
Erdmann and Johnson \cite[Theorem B]{EJ} for the occurrence of the
tilting summand of highest weight $(n-1,1)$ for $\mathrm{GL}(2)$
over an infinite field. Their criterion allows $n=p$ as an exception
among the powers of $p$. At $n=p$ our natural projection misses
the whole weight, as the following argument shows.
For $n\ge2$ the weight $(n-1,1)$ is one dimensional, generated by
$(\operatorname{ad}x)^{n-1}y$, where $\operatorname{ad}x$ means
bracketing on the left by $x$. Outside the powers of $p$ it occurs
in $D_n$, by \eqref{eq:recur}. If $n=p^a$, its generator is the
sum of all words with this content: the coefficients of $(1-t)^{n-1}$
are all one in $k$. Any idempotent in place permutations with image
in $L_n$ has augmentation zero, by evaluation on $x^{\otimes n}$.
It kills the sum. In particular the idempotent for $P_n$ acts as
zero on the point permutation module in this case.

For later use, the dimensions at $(n-2,2)$ and $(n-2,1,1)$ are
$\lfloor(n-1)/2\rfloor$ and $n-1$, respectively. Suppose first
$n$ is not a power of $p$. Now $L_n=L(D)_n$. In tail degree two,
Lemma~\ref{lem:words} can only omit a term if $p=2$, $2\mid n$,
and then the only term in question is $L_2(D_{n/2})$.
Here $n/2$ is not a power of two and $D_{n/2,1}=Y$. This omitted
part is zero on equal tail letters and one dimensional on distinct
tail letters. In the latter case the order-two permutation of the
tail colors acts freely on the basis of tensor words. The image of
a natural tensor projection has even dimension, whereas $n-1$ is odd.
This proves the last row of the table in Theorem~\ref{th:content}.

\subsection*{Which ranks to compute}
Let $\omega\in k\Symn$ carry a word to its left-normed bracket by
permuting slots. Write $e$ for the place idempotent defining $P_n$.

\begin{lem}\label{lem:ranks}
On every simple place module $S$ over $k\Symn$, the ranks of $e$
and $\omega$ coincide. On an arbitrary module the rank of $e$ is
the sum of the ranks of $\omega$ on its composition factors.
\end{lem}
\begin{proof}
For a split group algebra $A$, an element $w\in A$ and a simple
left module $S$, the multiplicity of the projective cover of $S$ in
$Aw$ is $\rank(w\mid S)$. Indeed, restriction of maps
$A\to S$ to $Aw$ has image of this dimension by evaluating at $w$.
Projections onto projective summands extend by injectivity, giving
the upper bound. Conversely, take independent restrictions spanning
that image. They give a surjection from $Aw$ to a sum of that many
copies of $S$ by simplicity and $\End_A S=k$. Lift the maps on $A$
to the projective covers. The restriction to $Aw$ is onto modulo
the radical and so is a split surjection onto these covers.

The symmetric group is split in every characteristic \cite{J}.
Identify a labelled word with the permutation listing its letters.
A slot permutation acts by right multiplication by its inverse.
Writing $*$ for inversion extended linearly, $Ae^*$ is a maximal
projective summand in $A\omega^*$. Apply the preceding argument to
the dual simple module. Finally ranks of idempotents add in exact
sequences.
\end{proof}

Assume henceforth that $n=p^a$, $n\ge4$. Write $N$ for the point
module with basis $e_1,\ldots,e_n$, and $U$ for its augmentation
submodule. Give all permutation modules, and the exterior square
in the ordered wedge basis, their standard invariant forms.
For odd $p$ the unordered pair module decomposes as $N$ and a
simple summand. Indeed the incidence map sending $\{i,j\}$ to
$e_i+e_j$ times its transpose is $(n-2)I+J$, with $J$ all ones;
it is invertible since $J^2=nJ=0$. The kernel is spanned by the
rectangles
\[
                \{i,j\}-\{h,j\}-\{i,k\}+\{h,k\},
\]
with four distinct indices. To check the dimension take $i<j$,
$i\ge2,j\ge4$, and $h,k$ the first two other labels. The leading
pairs are distinct in lexicographic order and strictly larger than
the other pairs in their rectangles. There are $\binom n2-n$ of them.
An alternating difference on the disjoint transpositions $(i,h),(j,k)$
extracts a multiple of the rectangle given by its pairing. Thus the
nondegenerate kernel is simple. By Lemma~\ref{lem:ranks} the only
loss on unordered pairs is the rank one on $N$.

\subsection*{The exterior square}
Put $M=\bigwedge^2N$, with $e_i\wedge e_j$ written $[ij]$, and let
\[
   \partial[ij]=e_j-e_i,\qquad
   W=\ker\partial,\qquad R_0=W\cap W^\perp.
\]
Then $M/W\cong U$, and $W$ is spanned by triangles
$[ij]+[jk]+[ki]$ (take those through one fixed point for a basis).
As $\partial\partial^t=nI-J$, $R_0=\partial^t U$, a quotient of $U$.
For odd $p$, $W/R_0$ is simple if nonzero. Indeed, antisymmetrizing
on a triple gives twice the pairing with the corresponding triangle
times that triangle, and the triangles are conjugate.

If $p=2$, then $4\mid n$ and $M$ is the unordered pair module.
Let $S$ be the kernel of the coefficient sum on $W$. The rectangles
above span $S$, by the same dimension count since the sum on a
triangle is one. Also $R_0\subset S$. In $W/R_0$ the sum of all
pairs plus $\partial^t e_1$ is invariant, has coefficient sum one,
and is orthogonal to $S$. Indeed its boundary is zero, and
$\binom n2+n-1$ is odd. Thus $W/R_0$ is a sum of a trivial line
and the nondegenerate $S/R_0$. The latter is simple if nonzero by
the rectangle argument.

In both cases Lemma~\ref{lem:ranks} and the zero rank of $e$ on
point subquotients give
\begin{equation}\label{eq:rankformula}
      \rank(e\mid M)=\rank(\omega\mid W/R_0)
                     =\dim\omega W-\dim(\omega W\cap R_0).
\end{equation}
The image $\omega W$ has codimension one in $\omega M$.
Here are explicit details. The equivariant boundary sends $\omega M$
onto the one-dimensional $\omega N$: $\partial M=U$ and on $N$
the bracket map has nonzero opposite values on $e_1,e_2$, and zero
on $e_j$ for $j\ge3$. Its restriction to $U$ is still onto this
image. The nonzero columns on $M$ can only be those on $[1j],[2j]$
for $j\ge3$, which are opposite, and on $[12]$. Triangles with
one vertex $1$ and two vertices $\ge3$ give all differences
$\omega[1j]-\omega[1k]$. The triangle through $1,2,j$ gives
$\omega[12]-2\omega[1j]$. Hence the quotient is at most one
dimensional and the boundary proves equality.

\section{The rank obstruction in gap coordinates}\label{sec:cocycles}

For a vector of $M$ with coordinates $c_{ij}$, $i<j$, set
\[
    F(X,Y,Z)=\sum_{i<j} c_{ij} X^{i-1}Y^{j-i-1}Z^{n-j},
      \qquad u=X-Y,\quad v=Y-Z .
\]
For odd $p$, embed $M$ in the word space on two distinct tail
letters $y,z$ by antisymmetry. We read the coefficient with $y$
before $z$. In characteristic two use the same letter twice.
The bracket image $\omega M$ consists of all homogeneous symmetric
polynomials in $u,v$ of degree $n-2$, with the middle coefficient
zero when $p=2$.

Indeed, put $y_i=(\operatorname{ad}x)^i y$ and similarly for $z$.
Lazard elimination gives free generators $y_i,z_i$ for the ideal of the
tail letters. In tail degree two, $[y_i,z_j]$ contributes $u^i v^j$
to the indicated order. Antisymmetry of the two tail letters gives
$u^iv^j+u^jv^i$, with the middle monomial available for odd $p$.
For equal letters in characteristic two the same sum occurs, with
$i\ne j$. The boundary in Section~\ref{sec:pairs} amounts up to sign
to replacing one tail letter by $x$ (summing over the two occurrences
for equal letters). All these brackets with $i,j>0$ then vanish.
The boundary has rank one, so $\omega W$ consists precisely of these
polynomials with the two pure powers omitted.

For a vector in $R_0$ we have $c_{ij}=b_j-b_i$ with $\sum b_i=0$.
Put
\[
     H(X,Y)=\sum_i b_i X^{i-1}Y^{n-i},
     \qquad G(X,Y)=(X-Y)H(X,Y).
\]
Summing the two geometric differences gives
\begin{equation}\label{eq:gap}
       uv F(X,Y,Z)=G(X,Z)-G(X,Y)-G(Y,Z).
\end{equation}
For instance, the $b_j$ term in $F$ sums to
$(H(X,Z)-H(Y,Z))/(X-Y)$. The right hand side of \eqref{eq:gap}
has alternating sum zero on the faces of a quadruple of variables.
Thus for an element of the intersection in \eqref{eq:rankformula},
$K(u,v)=uvF$ satisfies
\begin{equation}\label{eq:coc}
       K(u,v)+K(u+v,w)=K(v,w)+K(u,v+w).
\end{equation}
It is symmetric of degree $n$, divisible by $u^2v^2$, and has
no middle term for $p=2$.

Conversely, given such a polynomial $K$, put
$G(X,Y)=-K(X-Y,Y)$. Equation \eqref{eq:coc} gives \eqref{eq:gap}
for $F=K/(uv)$. The factor $(X-Y)^2$ in $G$ ensures that $H$ has
coefficient sum zero. Thus $K\mapsto F$ identifies the indicated
cocycle space with $\omega W\cap R_0$. All identities here are
polynomial identities, even for a finite ground field.

\begin{lem}[Symmetric cocycle lemma in prime-power degree]\label{lem:coc}
For $n=p^a$, $a\ge1$, the degree $n$ symmetric solutions of
\eqref{eq:coc} without pure powers are spanned by
\[
           C_n(u,v)=\frac{(u+v)^n-u^n-v^n}{p}
                         \pmod p ,
\]
where division takes place over the integers.
\end{lem}
\begin{proof}
This is a special case of Lazard's lemma \cite[Lemme 3]{Laz}.
We include the coefficient proof. Write $c_i$ for the coefficient
at $u^iv^{n-i}$. Comparing the mixed monomials gives
\begin{equation}\label{eq:coeff}
          c_j\binom ji=c_i\binom{n-i}{j-i}
                    \quad(1\le i\le j<n).
\end{equation}
For $i=1$, this is $jc_j=(-1)^{j-1}c_1$. Thus in degree $p$,
$c_1$ determines the solution. For $n>p$ take $j=p$ to obtain
$c_1=0$, so only indices divisible by $p$ survive. On these,
$\binom{pb}{pc}\equiv\binom bc$ reduces \eqref{eq:coeff} to degree
$n/p$. This proves uniqueness up to one scalar. The displayed
polynomial is a solution before reduction, and its coefficient at
$h=p^{a-1}$ is $\binom{n-1}{h-1}\equiv(-1)^{h-1}\ne0$.
\end{proof}

If $p=2$, this very coefficient is forbidden by the middle-term
condition. If $a=1$, the linear endpoint is forbidden. For odd $p$
and $a\ge2$ the endpoint coefficients are zero since $n/p$ is
divisible by $p$, and the cocycle does occur. Thus the loss in
\eqref{eq:rankformula} compared with $\rank(\omega\mid M)$ is one
plus $\mathbf1_{\{p\ {\rm odd},\ a\ge2\}}$.

For odd $p$ the ordered pair module is the direct sum of the unordered
one and $M$. For $p=2$ it has two unordered pair subquotients, by
summing the two orders and taking the kernel. In particular the
rank of the idempotent doubles in this case, while the two Lie
dimensions are $(n-2)/2$ and $n-1$. This gives all the entries of
Theorem~\ref{th:content}. The equality assertion follows since
$2/(n-2)<3/(n-1)$ for $n>4$ and the losses at $r\ge3$ are uniformly
$o(1/n)$.

\section{All hooks in odd characteristic}\label{sec:hooks}

We now compute an entire family of multiplicities of the summand in
Theorem~\ref{th:main}. This part uses Lemma~\ref{lem:ranks}, but
does not require the estimates or the pair calculation.

Work over $\F_p$ and lift the projective part of $\Lie(n)$ to
$\Z_p\Symn$. Its ordinary character is denoted by $\Phi_n$. Write
$\chi_n$ for the ordinary Lie character and $B_n=\chi_n-\Phi_n$.
This is an actual character. Indeed, lift the inclusion of the
projective summand into the integral Lie lattice by projectivity.
The lifted map is injective with torsion-free cokernel since it is
injective modulo $p$. Here we use the usual lifting of projectives by
idempotents over a complete discrete valuation ring. The character
$B_n$ is supported on the principal block in the sense of ordinary
constituents, by Erdmann and Tan \cite[Theorem 3.1]{ETB} applied to
the reduction of this cokernel. This last fact will be needed only
for the application to contents.

Let $h_{n,j}$ and $b_{n,j}$ denote the multiplicities of the hook
$(n-j,1^j)$ in $\chi_n$ and $B_n$, respectively, taken as zero
outside $0\le j<n$. Use $t$ for the leg length variable, so that
$h_n(t)=\sum_j h_{n,j}t^j$ and similarly for $b_n$. Thus $h_n-b_n$ records the ordinary
hook multiplicities in the lift of the projective summand. The ordinary
input is explicit,
\begin{equation}\label{eq:hookord}
   (1+t)h_n(t)=\frac1n\sum_{d\mid n}\mu(d)(1-(-t)^d)^{n/d}.
\end{equation}
In fact the hook of leg length $j$ is the $j$th exterior power of
the ordinary standard representation \cite{J}. The full point
representation adds a trivial line. Now use the ordinary Lie
character on permutations of cycle type $d^{n/d}$, or Witt's
formula with exterior signs.

Here are the auxiliary numbers for the recursion. Denote the
coefficients of $a_m(t)$ by $a_{m,j}$. Set
\begin{equation}\label{eq:ha}
 a_m(t)=\frac{t}{1+t}\big(h_m(t)-b_m(t)\big)\quad(p\mid m),
       \qquad a_m(t)=0\quad(p\nmid m).
\end{equation}
For even $e\ge0$ put
\begin{equation}\label{eq:fg}
 f_{m,e}=\sum_{p^i\mid\gcd(m,e)}a_{m/p^i,e/p^i},\qquad
 \gamma_{m,e}=\sum_{p^i\mid\gcd(m,e)}h_{m/p^i,e/p^i}.
\end{equation}
Both sums include $i=0$.
The zero convention in \eqref{eq:ha} stops the first sum one
step earlier than the second. We use
$[u,v]_t=t^u+\cdots+t^v$ for $u\le v$, omitting terms of
multiplicity zero before forming any interval.

\begin{thm}\label{th:hooks}
Let $p$ be odd. If $p\nmid n$, then $b_n(t)=0$. For $n=pm$ with
$p\nmid m$ one has
\begin{equation}\label{eq:hook1}
 b_{pm}(t)=
 \sum_{j\ {\rm even}}h_{m,j}t^{pj+1}
       +\sum_{j\ {\rm odd}}h_{m,j}t^{p(j+1)-2}.
\end{equation}
For $n=pm$ with $p\mid m$ one has
\begin{equation}\label{eq:hook2}
 b_{pm}(t)=
 \sum_{e\ {\rm even}}\left(
   f_{m,e}[pe-2,pe+1]_t+
   (\gamma_{m,e}-f_{m,e})[pe+1,p(e+2)-2]_t\right).
\end{equation}
All coefficients $a_{m,j}$ and all interval multiplicities are
nonnegative integers. For $p\mid n$, $a_{n,j}$ is the rank of
$\omega$ on $\bigwedge^{j-1}(U/k\mathbf1)$ for $1\le j<n$.
\end{thm}

Thus only ordinary hook multiplicities and successive divisions by
$p$ are required. For instance in characteristic three
\[
 b_9=[1,4]_t,\qquad
 b_{18}=[4,7]_t+[7,10]_t+[13,16]_t .
\]
The overlap at $7$ records multiplicity two. The proof will explain
the two interval lengths in \eqref{eq:hook2}.

\begin{cor}\label{cor:tail}
Suppose $n\ge2$, $0<r<p$, and let $s$ be the number of distinct
letters in the tail. Then
\[
 \dim L_\alpha-\dim P_\alpha=
 \begin{cases}
 s& n=p,\\
 2^s-1 & n=p^a,\ a\ge2,\\
 0&\text{otherwise}.
 \end{cases}
\]
\end{cor}
\begin{proof}
The last case follows from Lemma~\ref{lem:words} for $D$:
any omitted factor needs at least $p$ tail letters. The case $p=2$
is already known. For odd $p$, \eqref{eq:hook1} gives $b_p=t$.
For $a\ge2$, put $m=p^{a-1}$. In \eqref{eq:fg} at $e=0$ one gets
$\gamma_{m,0}=1$ from $h_{1,0}$ alone, and $f_{m,0}=0$.
All intervals with $e>0$ start at or after $2p-2$. Thus
$b_{p^a,j}=1$ for $1\le j<p$.

The desired loss is the inner product of $B_n$ with the ordinary
permutation character on words of content $\alpha$. Indeed the
rank of an idempotent is preserved by lifting, and its rank in an
ordinary representation is the inner product with the character of
the corresponding left ideal. Inversion in Lemma~\ref{lem:ranks}
does not change these characters. For the ordinary Lie part the
same equality follows by taking the rank of $\omega/n$.

By Young's rule only partitions with first row $n-j$, $j\le r$,
occur. If such a partition has empty $p$-core, it must be a hook.
Use $j+1$ beta numbers, padding with zeros. The first beta number
is $n$ and the others sum to $j(j+1)/2$. Their residues must be
$1,\ldots,j$ in some order, since sliding beads on each runner to
the top gives the empty partition. The sum forces exactly the
numbers $1,\ldots,j$. This proves the assertion, and the principal
block has empty core \cite{J}. The Kostka number of the hook of
leg length $j$ is $\binom sj$: the entries below the corner are
any $j$ of the letters other than the smallest. Summing proves the
formula.
\end{proof}

\section{Two differentials and the projective character}\label{sec:exterior}

For the rest of the hook calculation the field is $\F_p$, $p$ odd.
Write $\mathcal L_n$ for the degree-$n$ part of the free Lie
superalgebra on $x$ even and $y$ odd. Concretely it is the subspace
of the free associative algebra spanned by brackets using
$[a,b]=ab-(-1)^{|a||b|}ba$. In characteristic three we use the
identity $[a,[a,a]]=0$ for odd $a$. Grade further by the number
$j$ of occurrences of $y$. Define two odd derivations by
\[
  \partial y=x,\quad \partial x=0,\qquad
  \delta x=y,\quad \delta y=0 .
\]
They have squares zero and $\partial\delta+\delta\partial=n$
in total degree $n$.

The full tensor space in bidegree $(n,j)$ is $\bigwedge^j N$ as
a place module, by marking the positions of $y$ in increasing order.
The signed place action produces precisely the exterior signs.
The two derivations are contraction by the point sum functional
and exterior multiplication by $\mathbf1$, respectively.
The image of $\omega$ is $\mathcal L_{n,j}$, since left-normed
superbrackets span by Jacobi. Its dimension is
$h_{n,j}+h_{n,j-1}$, as in characteristic zero. Indeed super PBW
gives the same Hilbert series in every odd characteristic: even
basis elements have arbitrary powers and odd elements have exponents
at most one. To recall why PBW applies, order a homogeneous basis and straighten
inverted neighbors by the signed interchange plus the bracket,
replacing a repeated odd element $a$ by $[a,a]/2$. This terminates
by length and inversion count. Overlaps on triples reduce to the
super Jacobi identity, with $[a,[a,b]]=[[a,a],b]/2$ for a repeated
odd letter and $[a,[a,a]]=0$ for three equal odd letters. Thus the
ordered monomials give a basis. Applied to the abstract free Lie
superalgebra, whose enveloping algebra is the tensor algebra, this
also identifies it with the concrete bracket space above.

\begin{lem}\label{lem:square}
For $p\mid n$,
\[
 a_{n,j}=\rank(\delta\partial\mid\mathcal L_{n,j})
        =\rank\left(\omega\mid\bigwedge^{j-1}(U/k\mathbf1)\right)
         \qquad(1\le j<n).
\]
\end{lem}
\begin{proof}
Write $D_*=U/k\mathbf1$. Its exterior powers are simple
\cite[Theorem 2]{Peel}. Here is a quick verification. The dot
product induces a nondegenerate form on $D_*$. For $v=e_i-e_h$,
the transposition $(i,h)$ acts by $1-vv^t$. On exterior powers,
$1-(i,h)$ acts by the derivation associated to $vv^t$, because
two copies of $v$ wedge to zero. The $vv^t$ span all self-adjoint
operators: the differences from a fixed point span $D_*$, and
taking their squares and the squares of their differences supplies
all symmetric tensors. In an orthogonal basis these operators and
their commutators span the full matrix algebra as a Lie algebra
since $2$ is invertible. The coordinate projections acting as
derivations separate all exterior basis vectors, and matrix units
connect them.

As $\partial$ maps $\bigwedge^jN$ onto $\bigwedge^{j-1}U$,
the image of $\delta\partial$ is a copy of
$\bigwedge^{j-1}D_*$. Both arrows commute with $\omega$, proving
the second equality. Use the filtration of $N$ with factors
$k,D_*,k$. The ranks of the idempotent on the exterior powers
are then obtained by multiplying the rank polynomial on
$\bigwedge^\bullet D_*$ by $(1+t)^2$, by Lemma~\ref{lem:ranks}.
Lifting the idempotent gives the same polynomial of ranks on
$\bigwedge^\bullet N$ as $(1+t)(h_n-b_n)$. This proves the first
equality and \eqref{eq:ha}, including zero coefficients at $0,n$.
\end{proof}

\subsection*{Squares and intervals}
For $p\mid n$ the two arrows make $\mathcal L_n$ a graded module
over the exterior algebra $\Lambda$ on $\delta,\partial$, of
degrees $1,-1$. We use three elementary facts about finite graded
modules over this algebra.
\begin{enumerate}
\item Each copy of a shifted regular module is a \emph{square}.
A generator of degree $j$ gives dimensions $1,2,1$ in degrees
$j-1,j,j+1$. The number of squares centered at $j$ in any module
$M$ is $\rank(\delta\partial\mid M_j)$. In fact a vector with
nonzero double image generates a free module, which splits since
$\Lambda$ is Frobenius. Take the degree-zero component of a
retraction for graded splitting. Continue until the double image
vanishes. By Lemma~\ref{lem:square}, after removing all squares of
$\mathcal L_n$ the remaining dimension polynomial is
\begin{equation}\label{eq:hsrem}
                    (1+t)b_n(t).
\end{equation}

\item The remainder is a sum of intervals of consecutive degrees,
one dimension in each, with arrows alternating in direction along
the interval. Indeed all composites of two arrows are zero. Split
each degree into the incoming space and a complement. This gives
representations of two disjoint alternating paths, decomposed into
intervals by the type $A$ quiver theorem
\cite[Theorem 2.5]{Gab}. In an interval the homologies
for $\delta$ and $\partial$ are the endpoints, each counted for the
missing arrow. A singleton counts for both. In odd length there is
one endpoint of each kind, in even length both endpoints are of one
kind. For $\delta+\partial$ the homology has dimension one for
odd length and zero for even length, by the rank of the alternating
path matrix. All three differentials are acyclic on a square.

\item A degree-preserving module map inducing isomorphisms on both
$\partial$ and $\delta$ homology identifies the remainders up to
isomorphism. Indeed adjoin a graded embedding of its source into a
free module to obtain an injection into the target plus that free
module. Such embeddings exist by dualizing free covers. The cokernel
has both homologies zero, hence is free by the interval description.
Split and cancel free modules.
\end{enumerate}

\section{The homology of one differential}\label{sec:disk}

Write $\mathcal P$ for the primitive space of the tensor
superalgebra, with both letters primitive. It is spanned by the
ordinary super Lie space $\mathcal L$ and the $p^i$th powers,
$i>0$, of its even basis elements. Indeed in the coproduct of a
PBW monomial the two outputs are ordered submonomials. Different
input monomials cannot cancel at a fixed pair of outputs, and a
single even power is primitive exactly at powers of $p$ by the
binomial criterion. Brackets of two primitives are in $\mathcal L$:
use $[z^p,w]=(\operatorname{ad} z)^p w$ successively for even $z$.
Each of $\partial,\delta$ sends $\mathcal P$ into $\mathcal L$.

We use the free differential Lie algebra calculation of Cohen, Moore
and Neisendorfer \cite[Proposition 4.9]{CMN}, also stated in
\cite[Theorem 2.7]{BH}. We give a PBW proof
to specify the operations on arbitrary restricted primitives, which
will matter when interchanging the two differentials.
Let $d$ be one of $\partial,\delta$. For even $z\in\mathcal P$ put
$v=dz$ and
\begin{align}
 \tau(z)&=d(z^p)=(\operatorname{ad}z)^{p-1}v,\nonumber\\
 w(z,v)&=\frac{\sum_{i=0}^{p-1}z^ivz^{p-1-i}
                   -(\operatorname{ad}z)^{p-1}v}{p},
  & \sigma(z)&=d w(z,v).\label{eq:ops}
\end{align}
The formula for $w$ is divided in integral noncommuting polynomials
before evaluation. Both cycles lie in $\mathcal L$. For the second
one, apply the formal derivation $dz=v$, $dv=0$ over the integers
to the numerator. The first term has derivative zero, while
\[
  d(\operatorname{ad}z)^{p-1}v
  =\sum_{a=1}^{(p-1)/2}\binom pa
       [(\operatorname{ad}z)^{a-1}v,(\operatorname{ad}z)^{p-1-a}v].
\]
To see this, commute $d$ past each $\operatorname{ad}z$,
using $[d,\operatorname{ad}z]=\operatorname{ad}v$. The coefficient
before pairing the two odd entries is
$\sum_{i=a-1}^{p-2}\binom i{a-1}=\binom{p-1}a$. Pairing adds
$\binom{p-1}{p-a}$.

\begin{lem}\label{lem:disk}
The homology of $\mathcal L_{pm}$ for $d$ consists of two copies
of the image of $d$ on $\mathcal P_m^{\rm even}$, via
$dz\mapsto[\tau(z)]$ and $dz\mapsto[\sigma(z)]$. A source of
degree $e$ in the $y$-grading gives degrees $pe+1,pe+2$ for $\delta$
and $pe-1,pe-2$ for $\partial$. In total degrees prime to $p$
the homology is zero. The homology of $\mathcal P$ for either arrow
is concentrated in even $y$-degrees.
\end{lem}
\begin{proof}
We first explain the calculation on one or more contractible pairs
of generators. A pair $a,da$ with $d^2a=0$ will be called a disk.
Split the ordinary Lie complex as a vector space into disks and
homology representatives, all homogeneous. For every even source $z$
of a disk, put
\[
      u_i=z^{p^i},\qquad v_i=d u_i,\qquad
      s_{i+1}=\sigma(u_i),\qquad i\ge0 .
\]
The proposed homology basis consists of all $v_i,s_i$ with $i\ge1$.

Here are details of the induction in total degree $N$. Assume these
representatives have already been used below $N$. Form a model of
the PBW monomials through degree $N$, using the chosen disk bases
also in degree $N$, and \emph{formal} copies of the proposed
homology symbols in place of the homology there. For an odd source
$z$ keep the factor with basis $(dz)^b,z(dz)^b$, $b\ge0$.
For each even source use one factor for every $i\ge0$ with basis
\begin{equation}\label{eq:pbwdisk}
 \left\{1,\ u_i^a,\ d(u_i^a)/a\ (1\le a<p),\
          w(u_i,v_i)\right\}\,s_{i+1}^b,\qquad b\ge0.
\end{equation}
Use the indicated differential on these symbols, in particular
$d w(u_i,v_i)=s_{i+1}$. Each factor is the unit plus disks:
the last type in \eqref{eq:pbwdisk} maps to $s_{i+1}^{b+1}$.
The tensor product of the factors is therefore acyclic in positive
total degree. Evaluate the symbols and multiply in a fixed order
in the actual tensor algebra. This is a chain map, and the target
is also acyclic in positive total degree since the generators are
a sum of disks.

In degree $N$ remove on each side the subcomplex of individual
Lie elements, using the disk and formal homology symbols in the
model. The induced map on quotients is an isomorphism. Indeed
the leading PBW monomials in \eqref{eq:pbwdisk}, before the factor
$s_{i+1}^b$, have $u_i$-exponent $0,\ldots,p-1$, with or without
$v_i$. For $w$ the top coefficient is one by summing the
coefficients in its defining formula. Here $u_i$ counts as $p^i$
copies of $z$ and $v_i$ as one Lie element. Reordering costs only
terms of lower PBW length. Thus the base-$p$ digits of the power
of $z$, the presence of each $v_i$ and the exponents of the
$s_i$ account for every nonsingleton PBW monomial exactly once,
up to a sign. This argument uses only Lie basis vectors below
degree $N$ on the quotients. The two long exact sequences now
give a homology isomorphism on the individual Lie subcomplexes,
proving the induction.

For $\mathcal P_m$, adjoining the powers of even Lie basis elements
enlarges the image of $d$ on even elements by exactly the odd
homology just found: powers of cycles are cycles and the other
powers give the independent $v_i$ modulo boundaries.
In particular $\mathcal P$ has no odd homology. A basis of the
image on its even part can be taken from even disk sources $z$
and their powers $u_i$. Applying \eqref{eq:ops} to these sources
gives precisely the claimed basis in degree $pm$.

Finally both operations are additive in homology. Apply the calculation
to two formal disks: in bracket length $p$ the mixed terms of either
operation are cycles in multidegrees having zero homology. Equivalently,
the Dynkin operator counting one of the disks retracts each mixed
part from the tensor algebra since the count is between $1$ and
$p-1$. Substituting restricted primitives takes these boundaries to
ordinary Lie boundaries, since all terms have bracket length at
least two. The operations vanish on cycles and scale by the $p$th
power, proving the stated linearity over $\F_p$.
\end{proof}

\section{Passing through degree \texorpdfstring{$p$}{p}}\label{sec:interval}

Write $\mathcal L_p(I)$ for bracket length $p$ on any graded
superspace $I$, retaining the internal degree of each generator.
Extend the two arrows as superderivations. If their anticommutator
is the scalar $m$ on $I$, it is zero on $\mathcal L_p(I)$.

\begin{lem}\label{lem:transfer}
Suppose $\mathcal P_m=\bigoplus I$ is a graded decomposition stable
under both arrows and each $I$ has homology of dimension at most
one for each arrow. Then
\begin{equation}\label{eq:transfer}
            \bigoplus_I\mathcal L_p(I)\longrightarrow\mathcal L_{pm}
\end{equation}
by substitution induces isomorphisms on both homologies, and hence
an isomorphism after removing squares.
\end{lem}
\begin{proof}
For either differential $d$, split $I$ into disks and at most one
homology letter. In $\mathcal L_p(I)$ every part involving more than
one of these summands is acyclic by the partial Dynkin projection
in the proof of Lemma~\ref{lem:disk}. The length-$p$ Lie space on
the single homology letter is zero, also for an odd letter. On one
disk the calculation there gives two classes precisely for an even
source. Their images are the classes of $\tau$ and $\sigma$ on that
source in $\mathcal P_m$. Together the differentials of these
sources give a basis of the image on the even part. Apply
Lemma~\ref{lem:disk} and the third fact of Section~\ref{sec:exterior}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hooks}]
In degree prime to $p$ use the ordinary Dynkin projection.
First take $n=pm$ with $p\nmid m$. Now
$\mathcal P_m=\mathcal L_m$, and $\delta\partial+\partial\delta=m$
splits this space into two-dimensional summands in consecutive
degrees with both arrows nonzero. Indeed $\delta\partial/m$ and
$\partial\delta/m$ are complementary idempotents, and $\delta$
takes the second image isomorphically onto the first.
The number starting at $j$ is $h_{m,j}$ by \eqref{eq:hookord}.
When $j$ is even, $\mathcal L_p$ on this pair has two $\delta$
homology classes at $pj+1,pj+2$ and no $\partial$ homology.
When $j$ is odd, there are two $\partial$ classes at
$p(j+1)-2,p(j+1)-1$ and no $\delta$ homology. In each case this
leaves just the indicated length-two interval after removing
squares. Apply Lemma~\ref{lem:transfer} and divide by $1+t$ in
\eqref{eq:hsrem}, proving \eqref{eq:hook1}.

Now let $p\mid m$. Use the decomposition into squares and intervals
of $\mathcal P_m$. By Lemma~\ref{lem:disk} the endpoints all
have even degree, so the intervals have odd length and
Lemma~\ref{lem:transfer} applies. We describe the contributions.

\emph{A square centered at even $e$.}
There is one even source for each differential, namely the top of
the square. The two $\delta$ endpoints in bracket length $p$ are
$pe+1,pe+2$, and the $\partial$ endpoints are $pe-1,pe-2$.
They give two intervals. To pair the endpoints, use $\delta+\partial$
on the square. It splits into one even-source disk and one odd-source
disk. The same one-differential calculation, using just parity,
gives homology dimension two in bracket length $p$. Thus both
intervals have odd length, pairing endpoints of the same parity.
They are
\[
                    [pe-1,pe+1],\qquad[pe-2,pe+2].
\]
After division by $1+t$ their contribution is $[pe-2,pe+1]_t$.

\emph{A square centered at odd $e+1$, or a three-term interval
with arrows from degrees $e,e+2$ to $e+1$, $e$ even.}
Here $\delta$ has an even source at $e$ and $\partial$ one
at $e+2$. The sum differential has one even source, with a single
homology letter in the three-term case. The same argument gives
the two intervals
\[
           [pe+1,p(e+2)-1],\qquad [pe+2,p(e+2)-2].
\]
The contribution after division is $[pe+1,p(e+2)-2]_t$.
For reference the homologies in bracket length $p$ for these two
calculations are as follows. The middle columns give degrees, the
last gives total dimension.
\[
\begin{array}{c|c|c|c}
\text{input}&H_\delta&H_\partial&\dim H_{\delta+\partial}\\ \hline
\text{square at }e &pe+1,\,pe+2&pe-2,\,pe-1&2\\
\text{square at }e+1\text{ or three terms}
 &pe+1,\,pe+2&p(e+2)-2,\,p(e+2)-1&2
\end{array}
\]

\emph{All other intervals.}
With even sinks there are no even sources. A singleton also
contributes nothing. In an interval with even sources take all
quotients keeping two consecutive sources and the sink between
them. These really are quotients, since the two arrows into the
retained sink come from the retained sources. On applying
$\mathcal L_p$ the map into the direct sum of these quotients'
Lie powers induces both homology isomorphisms: each even source
with nonzero $\delta$ appears exactly once as such, and likewise
for $\partial$. This follows by the disk calculation in
Lemma~\ref{lem:transfer}, now applied to the quotient maps.
Thus these intervals are accounted for by the three-term case.

It remains to verify the two counts. For even $e$ we claim
\begin{align}
 \gamma_{m,e}&=\rank(\delta\mid\mathcal P_{m,e}),\label{eq:plus}\\
 f_{m,e}&=\rank(\delta\partial\mid\mathcal P_{m,e})
                                         \quad(p\mid m).\label{eq:free}
\end{align}
Only for $p\mid m$ do we interpret $f_{m,e}$ as a double rank.
It then counts the even-centered squares. Every one of them
uses one even $\delta$ source at $e$. Each remaining such source
gives one long contribution. This yields \eqref{eq:hook2} once
the claims are established.

First $\rank(\delta\mid\mathcal L_{m,e})=h_{m,e}$ at even $e$.
Indeed, in solving for the outgoing rank by subtracting the
incoming rank and homology at successive degrees, the two terms
of each homology pair cancel through an even degree. The assertion
then follows from \eqref{eq:hookord}. Passing to $\mathcal P$
adds precisely the odd $\delta$ homology in degree $e+1$ to
the image. By Lemma~\ref{lem:disk} this adds the count for
$(m/p,e/p)$ if $p$ divides both indices and zero otherwise.
This proves \eqref{eq:plus} by induction.

For \eqref{eq:free}, the ordinary part gives $a_{m,e}$.
The additional rank is the rank of the map
\begin{equation}\label{eq:endpoint}
 H_{e-1}(\mathcal L_m,\partial)\longrightarrow
       \mathcal L_{m,e}/\delta\partial\mathcal L_{m,e},
                 \qquad [v]\longmapsto[\delta v].
\end{equation}
Indeed all odd $\partial$ classes are hit from the primitives and
the map kills changes by a boundary. On the intervals of
$\mathcal L_m$ this counts the $\partial$ endpoints in degree
$e-1$ with outgoing $\delta$. The length-two intervals in
\eqref{eq:hook1} have no such endpoint in odd degree. Among the
two pairs of odd-length intervals just calculated only the short
three-term interval has such an endpoint. It occurs at its lower
end. Thus we add $f_{m/p,e/p}$ if $p^2\mid m$ and $p\mid e$,
and zero otherwise. This is exactly the first sum of
\eqref{eq:fg}, with the cutoff in \eqref{eq:ha}. The induction
uses the intervals for $m$ established at the preceding step.
It proves the ranks, the nonnegativity and the theorem.
\end{proof}

\subsection*{The proportion on hooks}
The recursion gives a sharp exponential rate when each ordinary
hook is counted with its multiplicity. This is a different statistic
from the dimension ratio in Theorem~\ref{th:main}.

\begin{cor}\label{cor:hookrate}
As $m\to\infty$, uniformly in odd primes $p$,
\[
   \frac{b_{pm}(1)}{h_{pm}(1)}
     =(1+o(1))\,2^{-(p-1)m}\!
       \begin{cases}
          p & p\nmid m,\\
          p(p+1)/2 & p\mid m .
       \end{cases}
\]
\end{cor}
\begin{proof}
By \eqref{eq:hookord},
$h_m(1)\sim2^{m-1}/m$, $h_m(-1)=\mu(m)$ and $h'_m(-1)=O(m)$.
For the derivative, only exponents $m/d\le2$ contribute to the
quadratic term at $-1$. Equation \eqref{eq:hook1} gives the
first case. For the second case, first observe
$b_m(1)=O(m^2 2^{m/3})$ for $p\mid m$. Indeed for a degree $m=pl$
use \eqref{eq:hook1} or bound \eqref{eq:hook2} by
$2p\sum_e\gamma_{l,e}$ and use \eqref{eq:fg}. Hence
$|b'_m(-1)|\le m b_m(1)=o(h_m(1))$. By \eqref{eq:ha} we have
$a_m(1)\sim h_m(1)/2$ and
$a_m(-1)=b'_m(-1)-h'_m(-1)=o(h_m(1))$.
Taking even parts, the terms $i=0$ in \eqref{eq:fg} give
\[
    \sum_e f_{m,e}\sim h_m(1)/4,\qquad
    \sum_e\gamma_{m,e}\sim h_m(1)/2 ,
\]
since all smaller degrees contribute $O(m2^{m/3})$.
The interval lengths in \eqref{eq:hook2} give
$b_{pm}(1)\sim(p+1)h_m(1)/2$, as claimed.
\end{proof}

\section{Verification and scope}\label{sec:checks}

The proofs above do not use computed ranks. A separate finite-field
check uses the actual factors of the Dynkin operator on points, pairs
and exterior pairs. On the augmentations, rectangles and triangles,
pairing the operator with a spanning set on both sides gives its rank
on the quotient by the radical of the form. For comparison beyond
prime powers, when $p\mid n$ the symmetric pair kernel is simple
for odd $p$ as above. In characteristic two with $n$ even,
$S^\perp=\im\partial^t+\langle\mathbf1\rangle$ in the unordered
module. Its intersection with $S$ contains $\partial^t U$ with
quotient of dimension at most one, on which the action is trivial.
Indeed in $S^\perp$ the boundary condition leaves at most one
parameter modulo $\partial^t U$. The rectangle argument still applies
to $S$ modulo this radical. Together with the point factors this
gives the ranks used in the check. All $48$ choices with
$4\le n\le32$ or $n\in\{36,45,49\}$ and prime $p\mid n$ give the
table in Theorem~\ref{th:content}.

Two other checks work independently of the projective decomposition.
One counts blocks and rotations directly, tests the local switch
with neighboring letters, and compares the two generator series
by integer recursions. The other expands super Lyndon brackets
and the squares of odd Lyndon brackets on binary words. It applies
$\delta\partial$ in word coordinates and reads the rank using the
triangular leading words. This gives all the ranks $a_{n,j}$ in
Theorem~\ref{th:hooks} for odd $p\mid n$ with
$3\le n\le15$ or $n=18$, together with the first four ranks
at $(25,5)$ and $(27,3)$.

The \href{https://github.com/AxelHu/lean-formalizations/tree/main/lie-proportions}
{accompanying Lean development} verifies both estimates in
Theorem~\ref{th:main} in word coordinates, conditional on specified
free Lie inputs. It constructs the idempotent over the prime field
and checks maximality, the change of field and simultaneous weight
comparison. It counts the elimination chains in \eqref{eq:A} and
the primitive necklaces, constructs their bracket trees, and proves
the leading term and the split lower bound on actual tensor powers.
The estimates then use the logarithmic calculation and the count of
repeated letters. The inputs are the existence of the natural
generator spaces in Lemma~\ref{lem:small} with a basis indexed
by those chains, PBW independence of their ordered products, and
the ordinary bound $n\dim L_n(k^d)\le d^n$. It suffices to supply
these over $\F_p$. The standard multilinear dimension $(n-1)!$
is used as the denominator.

The development also verifies the scalar weighted Catalan estimate
from the finite recursion, the divisor correction in the trace bound,
and the polynomial obstruction in Section~\ref{sec:cocycles}.
For the hook calculation it checks that, after removal of squares,
a comparison inducing isomorphisms on both homologies is bijective
under the stated grading and arrow conditions. The actual homology
calculations on Lie spaces, the interval decomposition and the
application to ordinary characters are paper proofs.

\end{document}